\documentclass[10pt,letterpaper]{article}
\usepackage[margin=0.93in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universal snowflakes in a Banach space with separable third dual},pdfauthor={}}
\newcommand{\Z}{\mathbb Z}
\newtheorem*{theorem}{Theorem}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\begin{center}
{\Large\bfseries Universal snowflakes in a Banach space\\[3pt] with separable third dual}
\end{center}
\begin{abstract}
We construct a single Banach space with separable third dual into which every snowflake of every separable metric space embeds bi-Lipschitzly, with distortion depending only on the exponent. In particular, $c_0$ embeds both coarsely and uniformly into a space with separable bidual, answering Problem 27 of Baudier and Lancien. The construction uses a running minimum of distances to a dense sequence to produce paths of bounded variation in a James sum.
\end{abstract}

Kalton \cite[Theorem 3.6]{K} proved that if $c_0$ embeds coarsely or uniformly
into a Banach space, some iterated dual of that space is nonseparable.
Baudier and Lancien \cite[Problem 27, p.~256]{BL} ask whether the bidual
can be separable. We show that the first nonseparable dual can occur
as late as the fourth.
\begin{theorem}
There is a real Banach space $Y$ with separable third dual such that for
every separable metric space $(M,d)$ and $0<\alpha<1$ there exists
$F:M\to Y$ satisfying
\[
 10^{-\alpha}d(x,y)^\alpha\le\|F(x)-F(y)\|\le C_\alpha d(x,y)^\alpha
 \qquad(x,y\in M).
\]
\end{theorem}
For $M=c_0$ these bounds give both embeddings with the same map.
Composing with $Y\hookrightarrow Y^{**}$ also gives a separable dual
target. Sar{\i} \cite{S} obtained a coarse-Lipschitz embedding into a
separable dual. Our argument does not give linear compression at infinity.

\begin{proof}
We construct a family of spaces $J_q$ and use one copy at each dyadic
scale. At scale $s$ the aim is to separate points at distance at least
$5s$ by one while keeping the variation of each path bounded independently
of the number of coordinates it visits.

\paragraph{The space.}
For an integer $q\ge2$ use the following version of Bellenot's James sum
\cite{B}. Complete the space of paths $z_n\in\operatorname{span}(e_1,\dots,e_n)
\subset c_0$ (zero eventually) in the norm
\[
 \|z\|_{J_q}^q=\sup_{n_1<\dots<n_k}
 \left(\sum_{j<k}\|z_{n_{j+1}}-z_{n_j}\|_\infty^q+
 \|z_{n_k}\|_\infty^q\right).
\]
Each test ends with a return to zero. Singleton tests control each row.
Truncation $P_N$ after row $N$ is contractive by dropping later indices.

Successive finite interval blocks satisfy
$\|\sum u_i\|^q\le(1+2^q)\sum\|u_i\|^q$.
In any test the edges internal to an interval cost at most its block norm
to power $q$. Crossing edges charge each interval at most twice, including
the return, with factor $2^{q-1}$ by convexity. Hence finite coordinate
functionals are dense in $J_q^*$. Indeed a functional at distance
$\varepsilon>0$ from their span has norm at least $\varepsilon/2$ on
every tail since $\|I-P_N\|\le2$. It would take values above
$\varepsilon/4$ on successive finite unit blocks after choosing their signs.
The first $k$ such blocks would have a sum of norm at least
$k\varepsilon/(4\|f\|)$, where $f$ denotes the functional, contradicting
the block estimate as $q>1$.

Thus $J_q^{**}$ consists isometrically of all paths of finite norm in the
display above. The projections $P_N^{**}$ give consistent finite paths determining
the norm by dual density. Conversely the truncations of any such path
are bounded and eventually constant on each finite coordinate functional,
hence define a bidual element by density.

For each such path the supremum of internal variation sums on tails tends
to zero, since otherwise
one could concatenate arbitrarily many successive chains of positive
cost bounded away from zero. Thus the rows converge in $c_0$.
The limit map is contractive by singleton tests. Its kernel is $J_q$,
since for null paths $\|z-P_Nz\|^q$ is bounded by the tail variation
plus $2\sup_{n>N}\|z_n\|_\infty^q$, and the converse follows by density.
It is onto: for $v\in c_0$ choose increasing $N_j$ with truncation error
at most $2^{-j}$. Use that truncation on $[N_j,N_{j+1})$ and zero before
$N_1$. The jumps are summable. Thus $J_q^{**}/J_q\simeq c_0$ by the open
mapping theorem. Restriction $J_q^{***}\to J_q^*$ is onto with kernel isomorphic
to $\ell_1$. Both kernel and range are separable, as is $J_q^{***}$.
Restriction to this kernel maps the fourth dual onto $\ell_\infty$
by Hahn--Banach.
\newpage
\paragraph{One scale.}
Choose a dense sequence $(p_i)_{i\ge1}$ in nonempty $M$ and fix $s>0$.
For $x\in M$ write
\[
 d_i=d(x,p_i)/s,\qquad m_0=3,\quad m_n=\min(m_{n-1},d_n),
 \qquad r_n=\operatorname{med}(m_n,1,m_{n-1}).
\]
The running minimum $m_n$ decreases to zero. So does $r_n$, but the median
forces $r_n$ to visit one even if $m_n$ jumps straight from three to zero.
Set
\[
 \boxed{\displaystyle G_s(x)_n(i)=
   \min\big\{r_n,\ (m_{i-1}-r_n)_+,\ (3-d_i)_+\big\}.}
\]
For $i>n$ we have $m_{i-1}\le m_n\le r_n$, so the row lies in the required span. For fixed
$x$ the row is a $1$-Lipschitz function of the single decreasing parameter
$r_n$ and vanishes at parameter zero. Thus the path tends to zero and
has total variation at most three, including the return. In fact
$\|G_s(x)-P_NG_s(x)\|\le2r_{N+1}\to0$ by counting the initial jump
and telescoping the remaining lengths. Thus $G_s(x)\in J_q$.

At the first $n$ with $m_n\le1$ we have $r_n=1$. At the first $i$ with
$d_i\le2$ we have $i\le n$ and $m_{i-1}\ge2$. Hence the displayed entry
is exactly one. If $D=d(x,y)\ge5s$, then $d(y,p_i)\ge3s$ and the same
entry for $y$ vanishes. This gives separation by one.

Each $d_i,m_i,r_i$ changes by at most $D/s$, so corresponding entries
differ by at most $2D/s$. Every edge of a test on the difference path
has length at most $4D/s$ and the sum of their lengths is at most six.
With $\beta=1-1/q$, this gives
\[
 \|G_s(x)-G_s(y)\|^q\le6(4D/s)^{q-1},\qquad
 \|G_s(x)-G_s(y)\|\le6\min\{1,(D/s)^\beta\}.
\]

\paragraph{All scales.}
Choose the least integer $q\ge2$ with $\beta>\alpha$ and fix $o\in M$.
In $\ell_2(\Z;J_q)$ use
\[
 F(x)=\big(2^{j\alpha}(G_{2^j}(x)-G_{2^j}(o))\big)_{j\in\Z}.
\]
For $D>0$ the sum of squared differences is bounded by
\[
 36\left(\sum_{2^j\le D}2^{2j\alpha}
 +D^{2\beta}\sum_{2^j>D}2^{-2j(\beta-\alpha)}\right)
 \le C_\alpha^2 D^{2\alpha}
\]
by geometric summation, since $0<\alpha<\beta$. Taking $y=o$ first gives membership.
A single scale $D/10<2^j\le D/5$ gives distance at least $(D/10)^\alpha$.
Take the Hilbert sum over all integers $q\ge2$ for one target.
Countable Hilbert sums dualize coordinatewise, preserving separability
of the third dual.
\end{proof}

\paragraph{AI contribution statement.}
A human contributor selected the problem and directed the investigation.
OpenAI ChatGPT and Codex developed the mathematical arguments and
wrote the manuscript. A separate AI agent reviewed two working proofs,
one using tail maxima and the other using the running minimum presented
here. No independent human verification or formal proof is claimed.


\begin{thebibliography}{BL}\small
\setlength{\itemsep}{2pt}
\bibitem{BL} F.~P. Baudier and G. Lancien,
\emph{Asymptotic and nonlinear geometries of Banach spaces and their interactions},
preprint (2025), \arx{2512.00817}.
\bibitem{B} S.~F. Bellenot, \emph{The $J$-sum of Banach spaces},
\href{https://doi.org/10.1016/0022-1236(82)90063-5}{J. Funct. Anal. \textbf{48} (1982), 95--106}.
\bibitem{K} N.~J. Kalton, \emph{Coarse and uniform embeddings into reflexive spaces},
\href{https://doi.org/10.1093/qmath/ham018}{Quart. J. Math. \textbf{58} (2007), 393--414}.
\bibitem{S} B. Sar{\i}, \emph{A coarse-Lipschitz embedding of $c_0$ into a separable dual Banach space},
preprint (2026), \arx{2608.04117}.
\end{thebibliography}
\end{document}